\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.6cm,centering,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks
\newcommand{\cB}{\mathcal B}

\hypersetup{pdftitle={Ultraflat polynomials with prescribed coefficient moduli}}
\title{\bfseries Ultraflat polynomials with prescribed coefficient moduli}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\hypersetup{pdfauthor={Ziming Wang}}
\begin{document}
\maketitle
\vspace{-2.2em}
\begingroup
\renewcommand\thefootnote{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 42A05.
Secondary 30C10, 42A61.\par
\textit{Key words and phrases.} Ultraflat polynomials, unimodular coefficients,
stationary phase, Fourier coefficients, random rounding.}
\endgroup
\begin{abstract}
For every $n\ge2$ there is a polynomial with $n+1$ unimodular coefficients
whose modulus differs from $\sqrt n$ by at most $Cn^{1/4}(\log n)^{3/2}$
on the whole unit circle. This improves the exponent $7/18$ in the
existence theorem of Bombieri and Bourgain \cite[Theorem~4]{BB}.
For every fixed $\lambda>0$ we also construct ultraflat polynomials
with coefficient moduli $j^\lambda$, answering a question of Nevai
and Erd\'elyi \cite[p.~592]{NE}. The phases may depend on the degree.
The construction prescribes two different speeds for the phase derivative
on its increasing and decreasing branches. This leaves room to correct the
moduli of the Fourier coefficients without removing an exceptional arc.
\end{abstract}
\tableofcontents

\section{Introduction}
\subsection{Background and motivation}
Write $e(t)=\exp(2\pi i t)$. For a polynomial $P_n(z)=\sum_{j=0}^n c_jz^j$
with $|c_j|=1$, Parseval's identity gives $\|P_n\|_{L^2(\T)}=\sqrt{n+1}$.
One asks how small the uniform deviation of $|P_n|$ from this value can be.
An ultraflat sequence has deviation $o(\sqrt n)$, as in the construction
of Kahane \cite{Ka}. The coefficients at different degrees need not agree.
This freedom is essential. Erd\'elyi \cite{Er} proved that the full sequence
of partial sums of a single unimodular power series cannot be ultraflat.

Bombieri and Bourgain \cite[Theorem~4 and Remark~5]{BB} proved that the
modulus can be kept within $O_\eps(n^{7/18+\eps})$ of $\sqrt n$ at every
point of the circle. They also noted that a power of $\log n$ can replace
$n^\eps$. Their Theorem~3 gives the smaller error
$O_\eps(n^{1/4}(\log n)^{3/4+\eps})$ outside a short arc. On that arc
only the upper estimate is available. A single small value of $|P_n|$
on the arc can spoil ultraflatness. Here we obtain the exponent $1/4$
on both sides of $\sqrt n$ on the whole circle, with a larger logarithmic
factor. The argument is probabilistic and does not give the effective
construction studied in \cite[Theorem~7]{BB}.

Nevai and Erd\'elyi \cite[p.~592]{NE} asked whether ultraflatness is
possible with prescribed moduli $j^\lambda$ for each fixed $\lambda>0$,
even along a subsequence of degrees. The choice $\lambda=1$ asks for a
unimodular polynomial whose derivative has nearly constant modulus. For
general $\lambda$ the coefficients near the left endpoint are small
relative to the typical coefficient. A uniform additive error for the
individual coefficients would therefore be insufficient.

All our coefficients have freely chosen complex phases. OpenAI \cite{OAI}
obtained ultraflat polynomials with real signs at every sufficiently large
length, and Kline \cite{Kl} gave an explicit rate for that construction.
The sign constraint is stronger in the unweighted problem. The bounds in
those works do not give the power saving or the variable coefficient
moduli considered here.

\subsection{Main results}
\begin{theorem}\label{unweighted}
For every $n\ge2$ there are $c_0,\ldots,c_n\in\C$ of modulus one such that
\begin{equation}\label{flat}
 \sup_{t\in\R}
 \left|\,\left|\sum_{j=0}^n c_j e(jt)\right|-\sqrt n\,\right|
 \lesssim n^{1/4}(\log n)^{3/2}.
\end{equation}
\end{theorem}

We obtain this result as a special case of a weighted estimate.
Let $\lambda,\mu\ge0$ and let $\psi$ be real analytic and strictly
positive on a neighborhood of $[0,1]$. Define
\begin{equation}\label{weight}
 w(x)=x^\lambda(1-x)^\mu\psi(x),\quad
 I=\int_0^1 w(x)^2\,dx,\quad
 \ell_n=\begin{cases}
 \log n&\text{if }\lambda\mu=0,\\
 1&\text{if }\lambda\mu>0 .
 \end{cases}
\end{equation}
An endpoint factor with exponent zero is interpreted as one.

\begin{theorem}\label{weighted}
For every $w$ in \eqref{weight} and every $n\ge2$ there are complex
numbers $c_0,\ldots,c_n$ of modulus one such that
\begin{equation}\label{weightedbound}
 \sup_{t\in\R}
 \left|\,\left|\sum_{j=0}^n c_j w(j/n)e(jt)\right|-\sqrt{nI}\,\right|
 \lesssim_w n^{1/4}(\log n)\sqrt{\ell_n}.
\end{equation}
\end{theorem}
For each $n$ the phases may be chosen separately. If $\mu>0$ the
coefficient at $n$ vanishes, so $n$ specifies the grid and the actual
degree is $n-1$. Since $w^2$ has bounded variation,
$\sum_{j=0}^n w(j/n)^2=nI+O_w(1)$ by the Riemann sum estimate.
Consequently one may replace $\sqrt{nI}$ by the exact root mean square.
Taking $w=1$ proves Theorem~\ref{unweighted}. For $w=x^\lambda$
we obtain the following answer to \cite{NE}.

\begin{corollary}\label{nevai}
For every fixed $\lambda>0$ and every $n\ge2$ there exist $|c_j|=1$
such that
$$
 \sup_{|z|=1}\left|
 \frac{\sqrt{2\lambda+1}}{n^{\lambda+1/2}}
 \left|\sum_{j=1}^n c_jj^\lambda z^j\right|-1
 \right|\lesssim_\lambda n^{-1/4}(\log n)^{3/2}.
$$
In particular a unimodular polynomial $P_n$ can be chosen with
$|P_n'(z)|=(1+o(1))n^{3/2}/\sqrt3$ uniformly for $|z|=1$.
\end{corollary}
\begin{proof}
Multiply \eqref{weightedbound} by $n^\lambda$ and use
$I=1/(2\lambda+1)$. For $\lambda=1$ the sum is $zP'_n(z)$, with
an arbitrary constant coefficient of modulus one in $P_n$.
\end{proof}

To explain the construction, suppose that $f(t)=e(\varphi(t))$ is periodic
and that the derivative of the phase passes through a frequency $v$.
If $h(v)=|dt/dv|$, the size predicted by stationary phase is $\sqrt{h(v)}$.
We want to keep $\sqrt{nT}\,|\widehat f(k)|$ below $w(k/n)$ while making the
normalizing factor $T$ close to $I$. A single slow passage would lead to
a discontinuity in the phase derivative at the end of the period.
We let the derivative return along a faster branch. The cost of this branch
is paid for by decreasing the square root of the inverse speed on the slow
branch. The decrease grows near the endpoints, where the two stationary
points can merge.

The final step requires a pointwise bound for the retained coefficients
and a summable bound for the discarded tail. If the retained coefficients
are $b_k$, the cost of correcting their moduli depends on the total deficit
$\sum_k(w(k/n)^2-|b_k|^2)$. We use a random correction in the spirit of
K\"orner \cite{Ko} and Bombieri and Bourgain \cite[Lemma~15]{BB}.

\subsection{Organization}
Section~\ref{phase} constructs the phase and computes the two inverse
speeds. Section~\ref{inside} proves the required coefficient bounds in
the retained band. Section~\ref{contour} estimates the discarded tail.
Section~\ref{round} gives the rounding argument.

\subsection{Notation}
\begin{itemize}
\item On $\T=\R/\Z$ use normalized Lebesgue measure and
$\widehat f(k)=\int_0^1 f(t)e(-kt)\,dt$.
\item Write $X\lesssim Y$ for $X\le CY$ and $X\sim Y$ for
two-sided comparability. Constants may depend on the fixed weight
$w$. Additional dependence on the small parameter $\sigma$ is
indicated by a subscript. In particular an unsubscripted constant
in the coefficient estimates is independent of $\sigma$.
\end{itemize}

\section{Construction of the phase}\label{phase}
\subsection{Two passages through the frequency interval}

Fix the weight $w$. We first choose $0<\sigma<1/100$ sufficiently small
in terms of $w$. The contour width in Section~\ref{contour} will depend on
$\sigma$ and $w$. We then choose $K\ge1$ sufficiently large depending on
these fixed parameters, and finally take $n$ sufficiently large.
All estimates preceding the choice of $K$ hold for every fixed $K\ge1$
once $n$ is large enough.
Set
$$
 H=K\log n,\quad M=\sqrt n\,H,\quad
 D(v)=v(n-v)/n,\quad p(v)=w(v/n) .
$$
The function $D$ is comparable to $\min(v,n-v)$ on $[0,n]$.
Define $[L,U]$ by $p(v)D(v)\ge M$. This is a single interval for
large $n$, since $x^{1+\lambda}(1-x)^{1+\mu}\psi(x)$ is increasing
near zero, decreasing near one and bounded below on compact interior
intervals. We have $L=o(n)$, $n-U=o(n)$ and
\begin{equation}\label{edges}
 p(L)D(L)=p(U)D(U)=M,\quad D(v)\gtrsim M\quad(L\le v\le U).
\end{equation}

The two basic inverse speeds are
\begin{equation}\label{speeds}
 a(v)=\frac1n\left(p(v)-(1-\sigma)\frac M{D(v)}\right)^2,\quad
 b(v)=\frac{\sigma^2 H^2}{D(v)^2}.
\end{equation}
Writing $r=M/(pD)\in(0,1]$, we have
$$
 \frac{\sqrt{na}}p=1-(1-\sigma)r,\quad
 \frac{\sqrt{nb}}p=\sigma r,\quad
 p-\sqrt{na}-\sqrt{nb}=(1-2\sigma)M/D .
$$
In particular $p^2/n\ge a\ge b>0$ and $a\ge\sigma^2p^2/n$.
The last identity quantifies the margin available for the analytic joining
of the branches and for the error in the stationary phase estimate.
To join the passages analytically, set
\begin{equation}\label{angle}
 \begin{aligned}
 A&=(U-L)/2,\quad v=v(\theta)=(L+U)/2+A\sin\theta,\quad c=\cos\theta,\\
 \eta(v)^2&=\frac{\sigma^2}{\sqrt n\,p(v)},\quad
 R=(c^4+\eta(v)^4)^{1/4},\\
 J(\theta)&=\frac A2\left(a(v)(R+c)+b(v)(R-c)\right).
 \end{aligned}
\end{equation}
The fourth root is positive on the real line. Since $R>|c|$, $J$ is
strictly positive. Define
\begin{equation}\label{param}
 T=\int_0^{2\pi}J(\theta)\,d\theta,\quad
 t(\theta)=\frac1T\int_0^\theta J(s)\,ds,\quad
 \Phi(\theta)=\frac1T\int_0^\theta(v(s)+\nu)J(s)\,ds .
\end{equation}
Choose $|\nu|\le1/2$ so that $\Phi(2\pi)$ is an integer. This is
possible because changing $\nu$ adds the same amount to $\Phi(2\pi)$.
Consequently $f(t(\theta))=e(\Phi(\theta))$ defines a smooth function
on $\T$ with $|f|=1$. Since $t(\theta+2\pi)=t(\theta)+1$ and $J>0$, this parametrization is
invertible on the circle. The derivative of the phase with respect to $t$
is $v+\nu$. It increases on the branch $c>0$ and decreases on $c<0$.
We take each branch as one interval in a lift of the circle, using periodicity
whenever the interval crosses the original base point.

\subsection{Total time and the correction at a turn}

\begin{lemma}\label{total}
We have
\begin{equation}\label{totalest}
 |T-I|\lesssim H\ell_n/\sqrt n .
\end{equation}
In particular $I/2<T<2I$ for large $n$.
\end{lemma}
\begin{proof}
Replacing $R$ by $|c|$ in \eqref{angle} gives total time
$T_0=\int_L^U(a+b)\,dv$. For $r=M/(pD)$ the time lost at each frequency is
$$
 \frac{p^2}{n}-a-b
 =\frac{p^2}{n}\left(2(1-\sigma)r-((1-\sigma)^2+\sigma^2)r^2\right)
 \in[0,2Mp/(nD)] .
$$
The mass of $p^2/n$ on $[0,L]$ is at most
$C Lp(L)^2/n\lesssim M/n$ by \eqref{edges}. At the other end
the bound follows from $(n-U)p(U)^2/n\lesssim M/n$.
Moreover
$$
 \int_L^U\frac{p(v)}{D(v)}\,dv
 =\int_{L/n}^{U/n}\frac{w(x)}{x(1-x)}\,dx\lesssim\ell_n .
$$
For the correction, $R-|c|\lesssim\min(\eta,\eta^4/|c|^3)$.
Since $A\le n/2$ and $a+b\le2p^2/n$,
$$
 0\le T-T_0\lesssim
 \int_0^{2\pi} p^2\min(\eta,\eta^4/|c|^3)\,d\theta
 \lesssim n^{-1/2}.
$$
Indeed on $|c|\le n^{-1/4}$ the first integrand bound is
$p^2\eta=\sigma n^{-1/4}p^{3/2}$ and the set has length $O(n^{-1/4})$.
On its complement use $p^2\eta^4=\sigma^4/n$ and integrate $|c|^{-3}$.
This proves \eqref{totalest}.
\end{proof}

Write $d(v)=\min(v-L,U-v)$. The identities
\begin{equation}\label{scale}
 d(v)\le A c^2=\frac{(v-L)(U-v)}A\le 2d(v)\le4D(v),
 \quad A\eta^2\le \sigma^2 D(v)/H
\end{equation}
follow from $pD\ge M$. On the two open branches the inverse speeds
are respectively
\begin{equation}\label{actual}
 h_+=\frac{a+\gamma}{T},\quad h_-=\frac{b+\gamma}{T},\quad
 \gamma=\frac{a+b}{2}\left(\left(1+\frac{\eta^4}{c^4}\right)^{1/4}-1\right).
\end{equation}

\begin{lemma}\label{turn}
Where $|c|\ge\eta$, we have $\gamma\lesssim b$.
If $v_0=L$ or $U$, then on $|v-v_0|\le 2\sigma D(v_0)$,
$$
 D(v)\sim D(v_0),\quad p(v)\sim p(v_0),\quad
 a(v)+b(v)\lesssim \sigma^2 p(v_0)^2/n .
$$
At this turn the region $|c|<\eta$ is contained in an arc of
$t$-length $O(\sigma^4 p(v_0)/\sqrt n)$ whose complement on the
two adjacent branches consists of one interval on each side.
\end{lemma}
\begin{proof}
We have $|D'|\le1$ and $|p'/p|\le C/D$ on $(0,n)$.
Thus on the indicated interval
$$
 \left|\log\frac{p(v)}{p(v_0)}\right|
 \le \frac{2C\sigma}{1-2\sigma},\quad
 p(v)D(v)/M=1+O(\sigma).
$$
The speed bound follows from \eqref{speeds}.
When $d(v)\le\sigma D(v)$ we are in one such interval, so on
$|c|\ge\eta$ the same comparison gives $\gamma\lesssim b$.
If $d(v)>\sigma D(v)$, then
$$
 \gamma\lesssim \frac{p^2}{n}\frac{\eta^4}{c^4}
 \lesssim\frac{\sigma^4}{(A c^2)^2}\lesssim b/H^2 .
$$

If $|c|<\eta$, \eqref{scale} gives $d(v)\le\sigma^2 D(v)/H$.
In the half-period containing the turn $v_0$, this implies
$|c|\le C_0\eta(v_0)$ for a fixed $C_0$ depending on $w$.
Use the connected arc given by this last inequality around the turn.
Throughout it $d(v)\le C_0^2 A\eta(v_0)^2\le
C_0^2\sigma^2 D(v_0)/H$, so the same endpoint comparisons hold.
Here $J\lesssim\sigma^2p(v_0)^2\eta(v_0)$ and the angular length
is $O(\eta(v_0))$. The asserted time bound follows from \eqref{param}.
\end{proof}

\section{Fourier coefficients in the retained interval}\label{inside}
We separate the case of two well-localized stationary points from the case
where a frequency approaches either turn. In both cases we use the formula
\begin{equation}\label{int}
 \widehat f(k)=T^{-1}\int_0^{2\pi}
 e\left(\Phi(\theta)-kt(\theta)\right)J(\theta)\,d\theta .
\end{equation}
We retain the set
$$
 \cB=\{k\in\Z:L-\sigma D(L)\le k-\nu\le U+\sigma D(U)\}.
$$
It lies in $\{1,\dots,n-1\}$ for large $n$ by \eqref{edges}.
The use of the larger interval allows us to control the tail by
analytic continuation.

\begin{proposition}\label{band}
For sufficiently small fixed $\sigma$ and all sufficiently large $n$,
$$
 \sqrt{nT}\,|\widehat f(k)|\le p(k)\quad(k\in\cB).
$$
\end{proposition}

We use two elementary estimates in the $t$ variable. On an interval
where a real phase has monotone derivative of absolute value at least
$m>0$, the integral of its exponential is $O(1/m)$ by integration by
parts. If the second derivative has absolute value at least $m$,
the integral is $O(1/\sqrt m)$. Indeed the region where the first
derivative has absolute value below $\sqrt m$ has length at most
$2/\sqrt m$, and one uses the first estimate on either side. By partial
integration both bounds hold with a factor $\|g\|_\infty+\int |g'|$
for an amplitude $g$. For \eqref{int} the two derivatives in $t$ are
$v-u$ and $dv/dt$, where $u=k-\nu$.

\subsection{The increasing branch}
Suppose
\begin{equation}\label{middle}
 L+\sigma D(L)\le u\le U-\sigma D(U).
\end{equation}
Write $D_u=D(u)$ and $p_u=p(u)$. Since $D$ is $1$-Lipschitz,
$d(u)\ge\sigma D_u/(1+\sigma)$. Take $\delta=\sigma/100$ and a smooth
function $\chi$ equal to one on $[-1,1]$ and supported in $(-2,2)$.
On $|v-u|\le 2\delta D_u$ we have
$$
 d(v)\ge\sigma D_u/2,\quad D(v)\sim D_u,\quad p(v)\sim p_u .
$$
In particular $|c|\ge\eta$ by \eqref{scale}. On each branch the
integral with amplitude $1-\chi((v-u)/(\delta D_u))$ is
$O(1/(\delta D_u))$ by the first derivative estimate.

\begin{lemma}\label{main}
Under \eqref{middle} the integral on the increasing branch, with
amplitude $\chi((v-u)/(\delta D_u))$, has modulus at most
$\sqrt{h_+(u)}+O_\sigma(1/D_u)$.
\end{lemma}
\begin{proof}
Write $h=h_+$. On $|v-u|\le2\delta D_u$ we have
\begin{equation}\label{symbol}
 h(v)\gtrsim_\sigma p_u^2/n,\quad
 |h^{(j)}(v)|\lesssim_\sigma (p_u^2/n)D_u^{-j}\quad(0\le j\le5).
\end{equation}
The lower estimate follows from $a\ge\sigma^2p^2/n$. For the upper
estimates take complex disks around these real $v$ of radius
$c_w\sigma D_u$ with $c_w$ sufficiently small. Both $D$ and $p$ are
holomorphic there with absolute values comparable to $D_u$ and $p_u$.
Indeed the disks avoid $0,n$ and we take the branches of the powers
positive on the real interval. The factor $\psi$ is holomorphic and
nonvanishing in a fixed complex neighborhood of $[0,1]$.
Using $c^2=(v-L)(U-v)/A^2$ in \eqref{actual}, we obtain on the disks
$$
 \left|\frac{\eta^4}{c^4}\right|
 \lesssim_\sigma \frac{n}{p_u^2 D_u^2}\le C_\sigma H^{-2}.
$$
For large $n$ the ratio is smaller than $1/2$ in modulus, so the branch
of the fourth root equal to the positive root on the real interval is
holomorphic there. Also $M/D_u\le p_u$, hence $|a|+|b|\lesssim p_u^2/n$
on the disks. With $T\ge I/2$ we obtain $|h|\lesssim_\sigma p_u^2/n$.
Cauchy's inequalities now give \eqref{symbol}.

Use $y=(v-u)/D_u$ and define
$$
 B(y)=\frac{n h(u+D_u y)}{p_u^2},\quad
 \mathcal L=\frac{D_u^2p_u^2}{n}\ge H^2 .
$$
Up to a constant of modulus one the integral is
$$
 \frac{D_u p_u^2}{n}\int_{-2\delta}^{2\delta}
 e\left(\mathcal L\int_0^y sB(s)\,ds\right)\chi(y/\delta)B(y)\,dy .
$$
Set $F(y)=(2\int_0^1 sB(sy)\,ds)^{1/2}$ and $z=yF(y)$.
The identity $z^2/2=\int_0^y sB(s)\,ds$ gives
$dz/dy=B(y)/F(y)$ away from zero and then at zero by continuity.
By \eqref{symbol} this derivative is bounded above and away from zero
with bounds depending only on $w$ and $\sigma$. The new phase is $\mathcal L z^2/2$ and the new
amplitude $G(z)=\chi(y/\delta)F(y)$ has $G(0)=\sqrt{B(0)}$.
After extension by zero, its support and $C^4$ norm are bounded
in terms of $\sigma$ and $w$.

For completeness, Fourier inversion on $\R$ gives
\begin{align*}
 \int_{\R} e(\mathcal L z^2/2)G(z)\,dz
 &=\frac{e(1/8)}{\sqrt{\mathcal L}}
 \int_{\R}e(-\xi^2/(2\mathcal L))\widehat G(\xi)\,d\xi\\
 &=\frac{e(1/8)}{\sqrt{\mathcal L}}G(0)
 +O_\sigma(\mathcal L^{-3/2}).
\end{align*}
For the first equality insert $\exp(-\pi\tau z^2)$, evaluate the
Gaussian Fourier transform and let $\tau\downarrow0$. The original
integrand is dominated by $|G|$ and the transformed one by
$\mathcal L^{-1/2}|\widehat G|$. Both are integrable. Four integrations
by parts give $|\widehat G(\xi)|\lesssim_\sigma(1+|\xi|)^{-4}$.
The second equality follows from
$|e(-\xi^2/(2\mathcal L))-1|\le\pi\xi^2/\mathcal L$.
After multiplication by $D_u p_u^2/n$, the main term has modulus
$\sqrt{h(u)}$ and the error is $O_\sigma(1/(D_u\sqrt{\mathcal L}))$.
\end{proof}

\subsection{The decreasing branch and the two turns}
\begin{proof}[Proof of Proposition~\ref{band}]
In the range \eqref{middle} the localized part of the decreasing branch
has $h_-\lesssim b$ by Lemma~\ref{turn}. Hence
$|dv/dt|\gtrsim D_u^2/(\sigma H)^2$ there, and its integral is
$O(\sigma H/D_u)$. On the increasing branch
$\sqrt{T h_+(u)}\le \sqrt{a(u)}+C\sqrt{b(u)}$.
Lemma~\ref{main} and the two estimates for the complementary parts give
\begin{equation}\label{room}
 \sqrt{nT}|\widehat f(k)|
 \le p_u-(1-\sigma)M/D_u+C\sigma M/D_u+
 O_\sigma(\sqrt n/D_u).
\end{equation}
Here $C$ is independent of $\sigma$. Indeed, the total variation of
$\chi((v-u)/(\delta D_u))$ on either branch is bounded by
$\int|\chi'|$, independently of the length of the localization interval.
Also $|p(k)-p_u|\lesssim 1/D_u$ by the derivative bound and $|k-u|\le 1/2$.
Choose $\sigma$ so that $(1+C)\sigma<1/2$. Since $M/\sqrt n=H\to\infty$,
the two remaining errors together are at most $M/(2D_u)$ for large $n$.

Otherwise $|u-v_0|\le \sigma D(v_0)$ at one end $v_0\in\{L,U\}$.
Write $D_0=D(v_0)$ and $p_0=p(v_0)$. Restrict first to
$|v-v_0|\le 2\sigma D_0$. Remove the connected arc in Lemma~\ref{turn}.
Its integral is $O(\sigma^4 p_0/\sqrt n)$, and on each remaining
interval $h_\pm\lesssim\sigma^2p_0^2/n$. The second derivative estimate
bounds the two integrals by $O(\sigma p_0/\sqrt n)$.
On the rest of each branch, including the opposite turn, use
$|v-u|\ge\sigma D_0$ and monotonicity. We obtain
$$
 |\widehat f(k)|\lesssim
 (\sigma+\sigma^4)p_0/\sqrt n+1/(\sigma D_0).
$$
After multiplication by $\sqrt{nT}$ this is at most
$C_w p_0(\sigma+\sigma^4+1/(\sigma H))$, since $p_0D_0=M$.
The logarithmic derivative bound in Lemma~\ref{turn}, used also just
outside $[L,U]$, gives $p(k)\ge p_0/2$. We may choose $\sigma$ small
enough for both this estimate and \eqref{room}, then take $n$ large.
This argument treats the two turns separately, even when their endpoint
values of $p$ have different orders of magnitude.
\end{proof}

\section{The Fourier tail}\label{contour}
\begin{proposition}\label{outside}
For the fixed $\sigma$ of Proposition~\ref{band}, we may take $K$
sufficiently large that
$$
 \sum_{k\notin\cB}|\widehat f(k)|\le n^{-10}.
$$
\end{proposition}

\subsection{An analytic neighborhood of the real axis}
Write $\rho(\theta)=(c^2+\eta(v)^2)^{1/2}$ on the real axis.
From \eqref{scale} we have $A\rho^2\lesssim D$.
Differentiating $\rho^2=c^2+\eta^2$ and using
$|d\eta/d\theta|\lesssim\eta A|c|/D$ gives
$|\rho'|\lesssim |c|/\rho+(A\eta^2/D)|c|/\rho\lesssim1$. We need two estimates on this scale.

\begin{lemma}\label{strip}
For every sufficiently small $\epsilon>0$ depending on $w,\sigma$,
the function $J$ extends holomorphically and periodically to
$$
 \{\zeta=\theta+i y:\theta\in\R,\ |y|<2\epsilon\rho(\theta)\}.
$$
Throughout this region,
\begin{equation}\label{stable}
 |v(\zeta)-v(\theta)|\lesssim\epsilon D(v(\theta)),\quad
 J(\zeta)/J(\theta)=1+O_\sigma(\epsilon).
\end{equation}
On the real axis one has
\begin{equation}\label{product}
 \rho(\theta) J(\theta)D(v(\theta))\gtrsim_\sigma H .
\end{equation}
\end{lemma}
\begin{proof}
Taylor's formula bounds the change in $v$ by
$C A(|c||y|+y^2)\lesssim\epsilon A\rho^2$. As $D(v)\le\min(v,n-v)$,
the analytic factors $D,p,\eta$ change by relative errors $O(\epsilon)$.
For $p$ this follows by taking the logarithms of $v$ and $n-v$ in the
right half-plane and using a fixed zero-free neighborhood for $\psi$.
For $a$ the relative error is $O(\epsilon/\sigma)$ since
$p-(1-\sigma)M/D\ge\sigma p$, and for $b$ it is $O(\epsilon)$.

Write $c_\zeta=\cos\zeta$. Then $c_\zeta=c+O(\epsilon\rho)$, so
$c_\zeta^4+\eta(v(\zeta))^4$ differs from $c^4+\eta^4\sim\rho^4$
by $O(\epsilon\rho^4)$. Take the principal fourth root. The larger
of $R+c$ and $R-c$ on the real line is comparable to $\rho$, so its
relative error is $O(\epsilon)$. For the smaller one use the identity
$$
 (R-c)(R+c)=\eta^4/(R^2+c^2)
$$
and $R^2+c^2\sim\rho^2$ on the real line. The denominator stays away
from zero at this scale since its change is $O(\epsilon\rho^2)$.
Thus the relative estimate holds even for the factor $R-|c|$ at points
where subtracting two comparable terms would lose precision.
Both summands defining $J$ are positive on the real line. Summing their
relative error bounds proves \eqref{stable}. All powers are taken with
fixed branches on the indicated neighborhoods, so the continuation is
single-valued and periodic.

Since $a\ge b$ we have $J\ge AbR$ on the real line, whence
$$
 \rho JD\gtrsim \sigma^2 H^2 A(c^2+\eta^2)/D .
$$
If $d(v)\ge\sigma D$, use $Ac^2\ge d(v)$. Otherwise Lemma~\ref{turn}
gives $pD\lesssim M$ and $A\eta^2/D=\sigma^2 A/(\sqrt n\,pD)
\gtrsim \sigma^2/H$ since $A\sim n$. This proves \eqref{product}.
\end{proof}

\subsection{Deformation above and below the axis}
\begin{proof}[Proof of Proposition~\ref{outside}]
For $k\notin\cB$ and all $v\in[L,U]$,
\begin{equation}\label{separation}
 |k-\nu-v|\gtrsim_\sigma D(v)(1+|k|/n).
\end{equation}
In fact, for the nearer end $v_0$ to $k-\nu$, the distance is at
least $\sigma D(v_0)+|v-v_0|$, and $D$ is $1$-Lipschitz.
For $|k|>2n$ also use $|k-\nu-v|\ge |k|/3$.

Let $s=1$ if $k-\nu>U$ and $s=-1$ if $k-\nu<L$.
The region of Lemma~\ref{strip} is simply connected. Extend the
primitives \eqref{param} there and write $F_k=\Phi-kt$. Along the
vertical segment $\zeta=\theta-is y$, $0\le y\le\epsilon\rho(\theta)$,
\begin{align*}
 \frac{d}{dy}\Im F_k(\theta-is y)
 &=\Re\left(s(k-\nu-v(\zeta))J(\zeta)/T\right)\\
 &\gtrsim |k-\nu-v(\theta)|J(\theta).
\end{align*}
Indeed \eqref{stable} and \eqref{separation} give a relative error
$O_\sigma(\epsilon)$, and the real value at $y=0$ is positive.
Choose $\epsilon$ accordingly. Integration and \eqref{product} give
$$
 \Im F_k(\theta-is\epsilon\rho(\theta))
 \gtrsim_\sigma H(1+|k|/n).
$$
The increments of $\Phi$ and $t$ over a period are integers, so the
vertical sides cancel in the contour deformation of \eqref{int}.
On the new curve $|J(\zeta)d\zeta|\lesssim J(\theta)\,d\theta$ by
\eqref{stable} and the bound on $\rho'$. Thus for some $c_\sigma>0$,
$$
 |\widehat f(k)|\lesssim \exp(-c_\sigma H(1+|k|/n))\quad(k\notin\cB).
$$
Summing the geometric series on the two half-lines yields
$$
 \sum_{k\notin\cB}|\widehat f(k)|
 \lesssim_\sigma e^{-c_\sigma H}
 \left(1+\frac{2}{\exp(c_\sigma H/n)-1}\right)
 \lesssim_\sigma n e^{-c_\sigma H}.
$$
Now fix $K$ so that $c_\sigma K>12$. The desired estimate holds for
all sufficiently large $n$.
\end{proof}

\section{Correction to the prescribed moduli}\label{round}
\begin{proof}[Proof of Theorem~\ref{weighted}]
For $0\le k\le n$ let $b_k=\sqrt{nT}\,\widehat f(k)$ if $k\in\cB$
and $b_k=0$ otherwise. Propositions~\ref{band} and \ref{outside} give
$$
 |b_k|\le p(k),\quad
 \left\|\sum_{k=0}^n b_k e(kt)-\sqrt{nT}f(t)\right\|_\infty
 \lesssim n^{-9}.
$$
Write $r_k=(p(k)^2-|b_k|^2)^{1/2}$. By bounded variation of $w^2$,
Parseval's identity, and Lemma~\ref{total},
\begin{align*}
 V=\sum_{k=0}^n r_k^2
 &= n(I-T)+O(1)+nT\sum_{k\notin\cB}|\widehat f(k)|^2\\
 &\lesssim \sqrt n H\ell_n .
\end{align*}

Choose $|\omega_k|=1$ with $b_k=\omega_k|b_k|$, using any unit
complex number when $b_k=0$. For independent uniform random signs
$\xi_k$, the coefficients $b_k+i\xi_k\omega_k r_k$ have moduli $p(k)$
exactly. The correction polynomial is
$$
 Q(t)=\sum_{k=0}^n i\xi_k\omega_k r_k e(kt).
$$
When $V>0$, the inequality $\cosh x\le\exp(x^2/2)$ applied separately
to the real and imaginary parts gives
$\Pr(|Q(t)|>u)\le4\exp(-u^2/(4V))$ at any fixed $t$.
Take $m=\lceil8\pi n\rceil$ equally spaced points on $\T$.
With $u=2\sqrt{V\log(8m)}$, the probability of exceeding $u$ anywhere
on this grid is at most $1/2$. Choose signs for which the grid maximum
is at most $u$. Bernstein's inequality and approximation by the closest
grid point give
$$
 \|Q\|_\infty\le u+(2m)^{-1}\|Q'\|_\infty
 \le u+\tfrac18\|Q\|_\infty .
$$
Thus $\|Q\|_\infty\lesssim\sqrt{V\log n}$, also when $V=0$.

Writing the corrected coefficients as $c_kp(k)$, with $|c_k|=1$ also
where $p(k)=0$, we obtain
$$
 \sup_t\left|\,\left|\sum_{k=0}^n c_kp(k)e(kt)\right|-\sqrt{nI}\,\right|
 \lesssim n^{-9}+\sqrt{V\log n}+H\ell_n
 \lesssim n^{1/4}(\log n)\sqrt{\ell_n}.
$$
Here $|\sqrt{nT}-\sqrt{nI}|\lesssim H\ell_n$ by \eqref{totalest}.
Increasing the constant covers the finitely many smaller $n$.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}